\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{graphicx}
\usepackage[margin=1in]{geometry}
\newcommand{\plate}[5][tbp]{%
\begin{figure}[#1]\centering
\includegraphics[width=#3\linewidth]{figures/#2.pdf}
\caption{\small #4}\label{#5}
\end{figure}}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The bath cost of first-order nonreciprocity in thermal collisions},pdfauthor={Mark Gladden - Astra 6.2 Ultra}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\D}{\mathfrak D}
\newcommand{\B}{\mathcal B}
\newcommand{\Lind}{\mathcal L}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}

\newcommand{\arc}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\width}{width}
\numberwithin{equation}{section}
\title{The bath cost of first-order nonreciprocity in thermal collisions}
\author{Mark Gladden - Astra 6.2 Ultra\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A thermal operation can approach the identity because each collision is weak or because a collision of fixed strength becomes rare. For a fixed finite system at positive temperature, a bath-only polar decomposition bounds a thermal second moment by the channel's entanglement infidelity. The diamond-norm difference from the thermal Petz reverse, modulo Hamiltonian commutators that preserve energy, is controlled by the geometric mean of the second and fourth moments. At step size $h$, suppose the infidelity is $O(h)$ and this defect is bounded below by a positive multiple of $h$. Then the log bath dimension plus the inverse temperature times the bath spectral width is at least $\log(1/h)-O(1)$. Uniformly bounded budgets yield precisely the covariant detailed-balance generators up to commuting Hamiltonians, including for degenerate energies. Population cycles attain every subthreshold exponent. For a qutrit Poisson dephasing semigroup with rate $\lambda$, all population currents vanish, yet the infimum budget over exact finite-bath realizations at time $t$ is $\log(1/(\lambda t))+O(1)$. A four-level bath attains the leading coefficient without an external random coin.
\end{abstract}

\section{Two ways to make a small thermal step}
Consider three energy eigenstates. A phase operation $Z$ multiplies them by $1$, $e^{2\pi i/3}$ and $e^{4\pi i/3}$, respectively. Give the system a kick by $Z$ whenever a Poisson clock rings. In a short interval, one kick has probability proportional to the length of the interval, and two kicks have probability of second order. No energy populations move. The phases of the three coherences, however, cannot all be undone by changing the three energy levels: their rates have a nonzero sum around the triangle. A thermal bath can implement this process \emph{exactly} on each interval. One can let three bath levels encode the kick count modulo three, with their Gibbs probabilities equal to the three count probabilities. It is far less clear what every such implementation must pay. In particular, must some bath level have probability as small as the probability of two kicks?

Our answer separates what is intrinsic to this channel from what is specific to sampling its kick count. For a channel family with a finite derivative at zero, a first-order violation of dissipative reciprocity requires a bath resource growing at least logarithmically in inverse time, even with complete freedom to change the joint unitary at each step. But the two-kick probability need not be a Gibbs probability. By adjusting phases on three equally probable active bath levels, one can realize the exact channel using active weights of \emph{first} order. The two constructions differ by a factor of two in the leading logarithmic cost.

We first prove a finite-collision inequality (Theorem~\ref{thm:finite}); it assumes neither a Taylor expansion nor a bound on the joint interaction. The starting point is a gauge choice: a bath may undergo a large unitary transformation without changing the reduced channel at all. Removing this invisible motion gives an observable bound on a joint second moment. Unitarity cancels the leading contribution to the difference between the forward and reversed dissipations, leaving a fourth moment. We use these bounds to characterize regular tangents, exhibit the full range of sharp exponents with population cycles, and determine the leading optimal cost of the phase process (Theorem~\ref{thm:exact}).

Thermal population quasicycles and Gibbs-preserving scattering that breaks detailed balance are already known \cite{horodecki,alicki}. Weak-collision and scattering limits have a substantial repeated-interaction theory \cite{attal,dhahri,barra}. In particular, logarithmically shifting effective Gibbs levels to produce low-density noise is not a new mechanism \cite{dhahri}. The triangle obstruction in dephasing and its relation to Poisson noise are also known \cite{fagnola}. Our question concerns bounds that apply to \emph{every} finite thermal dilation, and whether their cost exponents are attained, including for the exact finite-time channel rather than just its derivative.

\section{Thermal operations and their reciprocity defects}
The system has a fixed finite-dimensional Hilbert space and Hamiltonian $H_S$. Fix $0<\beta<\infty$, write $g=e^{-\beta H_S}/\Tr e^{-\beta H_S}$ and $g_*=\lambda_{\min}(g)>0$. A thermal operation in this paper means a single collision
\begin{equation}\label{eq:collision}
 \Phi(X)=\Tr_B U(X\otimes b)U^\dagger,\qquad
 b=\frac{e^{-\beta H_B}}{\Tr e^{-\beta H_B}},\qquad
 [U,H_S\otimes I+I\otimes H_B]=0
\end{equation}
with a finite bath of dimension $d_B$. The bath is initially uncorrelated with the input. Put $b_*=\lambda_{\min}(b)$ and
\begin{equation}\label{eq:budget}
 \B=\log d_B+\beta\width(H_B),\qquad
 \width(H_B)=\lambda_{\max}(H_B)-\lambda_{\min}(H_B).
\end{equation}
Logs are natural. Every source of randomness in a realization must be part of this bath. Changes of energy origin do not alter $\B$. Different steps may use different baths. This is neither a work cost nor an entropy production. From energy conservation, $U$ commutes with the joint Gibbs state $\tau=g\otimes b$. Thus $\Phi(g)=g$, and $\Phi$ commutes with conjugation by $e^{-iuH_S}$ at each real $u$.

Fix an orthonormal energy eigenbasis on each factor and denote the eigenvalues of $g,b$ in these bases by $g_i,b_a$. Let $\Omega_g=\sum_i\sqrt{g_i}\ket{i,i}$ and write
\begin{equation}\label{eq:obs}
 \delta=1-\bra{\Omega_g}(\Phi\otimes\id)(\proj{\Omega_g})\ket{\Omega_g},\qquad
 T_{ji}=\bra j\Phi(\proj i)\ket j,\qquad F_{ji}=g_iT_{ji}.
\end{equation}
The infidelity $\delta$ tests a purification, not just the stationary marginal. The equilibrium traffic and its imbalance are
\[
 a=\sum_{i\ne j}F_{ji},\qquad J=\tfrac12\sum_{i\ne j}|F_{ji}-F_{ij}|.
\]
With energy degeneracies these two statistics refer to the chosen basis. For the basis-independent test let
\begin{equation}\label{eq:kappa}
\begin{aligned}
 T^\sharp(X)&=g^{1/2}T^*(g^{-1/2}Xg^{-1/2})g^{1/2},\\
 \kappa(T)&=\inf_{q=q^\dagger,\ [q,H_S]=0}
 \norm{T-T^\sharp-i[q,\,\cdot\,]}_\diamond .
\end{aligned}
\end{equation}
Here $T^*$ is the Hilbert--Schmidt adjoint and the diamond norm is the trace-norm operator norm stabilized by an identity ancilla of system dimension. The formula applies to channels and generators alike. For a Gibbs-preserving channel the Petz reverse $\Phi^\sharp$ is a channel \cite{alhambra}. The subtraction removes commutators generated by energy-preserving Hamiltonians. It does not set the defect of every finite unitary channel to zero: for the phase kick $Z$ in Section~\ref{sec:phase} the same cyclic averaging argument used there gives $\kappa(\Ad_Z)=2$. Detailed balance here means self-adjointness under $\sharp$ for the dissipative part of a covariant generator. No physical antiunitary time reversal is specified.

\section{A bound for one collision}\label{sec:one}
\begin{theorem}[Finite-collision reciprocity]\label{thm:finite}
For every realization \eqref{eq:collision},
\begin{align}
 J&\le \min\left\{\delta,\ \frac{2\delta^{3/2}}{\sqrt{g_*b_*}}\right\},\label{eq:J}\\
 \kappa(\Phi)&\le
 \min\left\{\frac{4\delta}{g_*},\
 \frac{4\sqrt2\,\delta^{3/2}}{g_*^{3/2}\sqrt{b_*}}\right\}.\label{eq:K}
\end{align}
In either bound $1/\sqrt{b_*}$ can be replaced by $e^{\B/2}$. If $H_S$ is nondegenerate, $\kappa(\Phi)\ge 2J$.
\end{theorem}

\subsection{Removing the invisible bath rotation}
Set $V=\Tr_S[(g\otimes I)U]=\sum_i g_i B_i$, where $B_i=(\bra i\otimes I)U(\ket i\otimes I)$ acts on the bath. Each $B_i$ is a contraction conserving bath energy. Hence $V$ is a contraction commuting with $H_B$. In each square bath-energy block, the initial and final spaces of its polar partial isometry have the same dimension. Extend that isometry to a unitary within the block, and assemble the extensions into $W$. Then $V=W|V|$ and $[W,H_B]=0$. Set
\[
 K=(I\otimes W^\dagger)U,\quad A=K-I,\qquad
 M_2=\Tr(\tau A^\dagger A),\quad M_4=\Tr\bigl(\tau (A^\dagger A)^2\bigr).
\]
Partial trace over the output bath is invariant under $W$. Thus $K$ still realizes $\Phi$, commutes with total energy, and satisfies $\Tr_S[(g\otimes I)K]=|V|$. The following estimates hold for \emph{every} allowed polar extension. Unitarity gives
\begin{equation}\label{eq:cancel}
 [A,\tau]=0,\qquad A^\dagger A=AA^\dagger=-(A+A^\dagger).
\end{equation}
An ungauged $A$ could be large even for $\Phi=\id$. Figure~\ref{fig:gauge} shows where the compensating rotation acts.
\plate[b]{01-polar-gauge}{1}{\textbf{A.} Only the bath output is rotated before it is discarded. The rotation $W$ is chosen by a blockwise polar decomposition, not fitted to a system input. \textbf{B.} In that gauge the second moment of $A=K-I$ is controlled by the observed channel infidelity.}{fig:gauge}

For bath matrix blocks $U_{za}$ (operators on the system), the Kraus operators are $\sqrt{b_a}U_{za}$. The purification overlap in \eqref{eq:obs} for a Kraus operator $L$ is $|\Tr(gL)|^2$. Summation gives $1-\delta=\sum_{za}b_a|V_{za}|^2=\Tr(b|V|^2)$. Also $M_2=2-2\Tr(b|V|)$. Since $1-x^2\le2(1-x)\le2(1-x^2)$ on $[0,1]$, these trace identities imply
\begin{equation}\label{eq:mom}
 \delta\le M_2\le 2\delta.
\end{equation}
Weighted Cauchy--Schwarz on each diagonal system block gives
\[
 1-\delta=\sum_{az}b_a\left|\sum_i g_i (U_{za})_{ii}\right|^2
 \le\sum_{azi}b_a g_i |(U_{za})_{ii}|^2=1-a .
\]
Finally $\tau\ge g_*b_*I$ implies $M_2\ge g_*b_*\Tr(A^\dagger A)\ge g_*b_*\norm A^2$. Consequently
\begin{equation}\label{eq:fourth}
 M_4\le \norm A^2M_2\le M_2^2/(g_*b_*),\qquad b_*\ge e^{-\B},
\end{equation}
the last inequality following by shifting the bath ground energy to zero and bounding its partition function by $d_B$.

\subsection{Population blocks}
Write $P_i=\proj i\otimes I$ and $\norm X_\tau^2=\Tr(\tau X^\dagger X)$. For $i\ne j$, $P_jAP_i=P_jKP_i$ and $\norm{P_jAP_i}_\tau^2=F_{ji}$. Every $P_i$ commutes with $\tau$. Thus the block $P_iAP_j$ commutes with $\tau$, and cyclicity gives $\norm{P_jA^\dagger P_i}_\tau^2=F_{ij}$. Comparing $P_jAP_i$ with the \emph{negative} of $P_jA^\dagger P_i$ gives
\[
 |F_{ji}-F_{ij}|\le(\sqrt{F_{ji}}+\sqrt{F_{ij}})
 \norm{P_j(A+A^\dagger)P_i}_\tau.
\]
The squared first factors sum to at most $4a$ over ordered pairs. The squared second factors sum to at most $\norm{A+A^\dagger}_\tau^2=M_4$, because distinct blocks are orthogonal. Summing and dividing by two gives $J\le\sqrt{aM_4}$. Together with $J\le a\le\delta$ and \eqref{eq:mom}--\eqref{eq:fourth} this proves \eqref{eq:J}.

\subsection{Coherences and a common Stinespring space}
For the bath block $K_{za}$, energy conservation gives a system energy change $E_a-E_z$. Hence
$g^{1/2}K_{za}^\dagger g^{-1/2}=\sqrt{b_z/b_a}\,K_{za}^\dagger$. The reversed Kraus family is $\{\sqrt{b_z}K_{za}^\dagger\}_{za}$. This is exactly the dilation with $K^\dagger$ in place of $K$ and unchanged $b$. Define
\[
 C=(A-A^\dagger)/(2i),\quad c_S=\Tr_B[C(I\otimes b)],\qquad
 \Gamma_X(\rho)=\Tr_B X(\rho\otimes b)X^\dagger .
\]
The bath average of $C$ is a weighted sum of diagonal bath blocks, hence is Hermitian and commutes with $H_S$. Expanding $K=I+A$ and $K^\dagger=I+A^\dagger$, the identity parts cancel. Their terms linear in $A$ differ by the commutator with the bath mean of $A-A^\dagger$. We obtain the exact identity
\begin{equation}\label{eq:res}
 \Phi-\Phi^\sharp-2i[c_S,\,\cdot\,]=\Gamma_A-\Gamma_{A^\dagger}.
\end{equation}
Let $S_X$ map $\psi$ to $(X\otimes I)(\psi\otimes\Omega_b)$ using a fixed purification of $b$. Then $\Tr(g S_X^\dagger S_X)=\Tr(\tau X^\dagger X)$ and the channel term $\Gamma_X$ traces out both environment factors. Splitting $S_X\rho S_X^\dagger-S_Y\rho S_Y^\dagger$ into its two one-factor differences and using trace-norm contractivity under partial trace, also after stabilization, gives
\[
 \norm{\Gamma_X-\Gamma_Y}_\diamond
 \le(\norm{S_X}+\norm{S_Y})\norm{S_X-S_Y}.
\]
This is the elementary common-dilation direction of Stinespring comparison \cite{ksw}. Take $X=A$, $Y=-A^\dagger$. By \eqref{eq:cancel} and $g\ge g_*I$, the two squared operator norms are at most $M_2/g_*$, and the squared difference norm is at most $M_4/g_*$. Since $\Gamma_{-A^\dagger}=\Gamma_{A^\dagger}$, we get
\begin{equation}\label{eq:st}
 \kappa(\Phi)\le 2\sqrt{M_2M_4}/g_* .
\end{equation}
Taking instead the sum of the two completely positive map norms gives $2M_2/g_*$. Substitution of \eqref{eq:mom} and \eqref{eq:fourth} gives \eqref{eq:K}.

When $H_S$ is nondegenerate, any admissible $q$ is diagonal and its commutator on $\proj i$ vanishes. The population transition matrix of $\Phi^\sharp$ has entry $g_jT_{ij}/g_i$ in row $j$, column $i$, directly from \eqref{eq:kappa}. Measuring populations after testing input $\proj i$ gives a lower bound on the trace norm, and the $g_i$-average of these lower bounds is $\sum_{ij}|F_{ji}-F_{ij}|=2J$. The largest of the column trace-distance bounds is at least this weighted average. This completes the proof of Theorem~\ref{thm:finite}.

\paragraph{Observation with a constrained thermal marginal.}
Let $c\ge1$ and restrict stabilized state tests $\rho_{SR}$ to $\rho_S\le cg$. For $T=\Phi-\Phi^\sharp-2i[c_S,\,\cdot\,]$, with the particular $c_S$ fixed by the chosen gauge,
\begin{equation}\label{eq:constrained}
 \sup_{\rho_{SR}:\,\rho_S\le cg}\norm{(T\otimes\id_R)(\rho_{SR})}_1
 \le 2c\sqrt{M_2M_4}.
\end{equation}
Indeed one may purify each input, retaining the same system marginal, then discard the purifying factor at the end. On the purified unit vector $\psi$ the squared norms of $(S_X\otimes I)\psi$ are $\Tr(\rho_S S_X^\dagger S_X)$. They are bounded by $cM_2$ for $X=A,-A^\dagger$, and by $cM_4$ for $X=A+A^\dagger$. The same two-term difference proof now gives \eqref{eq:constrained}, in particular for $\Omega_g$ at $c=1$. This restriction removes $g_*$ from the observation estimate but not from \eqref{eq:fourth}.

\section{Tangents, logarithmic budgets and a tail criterion}\label{sec:tangent}
Take $h>0$ tending to zero in a fixed time unit. Build a thermal operation $\Phi_h$ for each $h$, allowing the entire dilation to vary. If $\Phi_h=\id+h\Lind+o(h)$ in any norm on maps on this fixed matrix algebra, then $\delta_h=O(h)$ by \eqref{eq:obs}. Also $\kappa(\Phi_h)/h\to\kappa(\Lind)$: reversal is continuous and real-linear, and distance to the subspace of allowed commutators is Lipschitz. In particular, $\kappa(\Lind)>0$ forces first-order channel nonreciprocity.

\begin{corollary}[Necessary resource]\label{cor:budget}
Suppose $\delta_h\le rh$ for a fixed $r>0$. If $J_h\ge jh$ or $\kappa(\Phi_h)\ge kh$, respectively, with positive $j,k$, then
\begin{align}
 \B_h&\ge\log(1/h)+\log\bigl(g_* j^2/(4r^3)\bigr),\label{eq:lowerj}\\
 \B_h&\ge\log(1/h)+\log\bigl(g_*^3 k^2/(32r^3)\bigr).\label{eq:lowerk}
\end{align}
More generally, $\B_h\le\alpha\log(1/h)+O(1)$ for $0\le\alpha\le1$ implies
\[
 J_h/h=O(h^{(1-\alpha)/2}),\qquad \kappa(\Phi_h)/h=O(h^{(1-\alpha)/2}).
\]
\end{corollary}
\begin{proof}
Substitute $rh$ and $e^{\B_h/2}$ in \eqref{eq:J} and \eqref{eq:K}; divide by $h$. Squaring and taking logarithms gives the two lower bounds.
\end{proof}

\begin{theorem}[Uniformly bounded bath-budget tangents]\label{thm:tangent}
A map $\Lind$ is the derivative at zero of a family of thermal operations with uniformly bounded budgets if and only if
\begin{equation}\label{eq:cone}
 \Lind=\mathcal D-i[H_c,\,\cdot\,],\qquad [H_c,H_S]=0,\qquad \mathcal D^\sharp=\mathcal D,
\end{equation}
where $H_c$ is Hermitian and $\mathcal D$ is a time-translation covariant GKSL generator. A single fixed finite bath suffices for the derivative in the converse direction.
\end{theorem}
\begin{proof}
Uniformly bounded budgets give $\kappa(\Phi_h)=O(h^{3/2})$. Thus $\kappa(\Lind)=0$. The commutator subspace in \eqref{eq:kappa} is finite-dimensional and closed. It follows that the antisymmetric part of $\Lind$ has the Hamiltonian form in \eqref{eq:cone}. The symmetric part $\mathcal D=(\Lind+\Lind^\sharp)/2$ is covariant and equals its reverse, since $\sharp$ is an involution. To see it is a generator of completely positive trace-preserving semigroups, put $\Psi_h=(\Phi_h+\Phi_h^\sharp)/2$. For each $h$, $\exp[u(\Psi_h-\id)/h]$ is a convex Poisson sum of channel powers for every $u\ge0$. Its limit $e^{u\mathcal D}$ is again a channel, by closedness of positivity of the Choi matrix and of trace preservation. This is precisely the finite-dimensional GKSL generator condition.

For the converse use the finite-dimensional detailed-balance normal form \cite[Theorem 3.1 and Appendix A]{carlen}. Its input in the observable picture is self-adjointness in the Gibbs GNS inner product. In our conventions put $\mathcal G_{1/2}(X)=g^{1/2}Xg^{1/2}$. The relation $\mathcal D^\sharp=\mathcal D$ gives $\mathcal D\mathcal G_{1/2}=\mathcal G_{1/2}\mathcal D^*$. Covariance implies that $\mathcal D^*$ preserves Bohr spaces, hence commutes with powers of $X\mapsto gXg^{-1}$. Write $\Delta_g(X)=gXg^{-1}$ and $R_g(X)=Xg$. Since $\mathcal G_{1/2}\Delta_g^{-1/2}=R_g$, composition on the right by $\Delta_g^{-1/2}$ gives $\mathcal D R_g=R_g\mathcal D^*$. This is self-adjointness of $\mathcal D^*$ for $\langle X,Y\rangle_g=\Tr(X^\dagger Yg)$. No ergodicity is needed for the cited normal form. In Schr\"odinger convention it gives
\begin{equation}\label{eq:pair}
 \mathcal D=
 \sum_{\nu>0,l}\gamma_{\nu l}
 \bigl(\D[L_{\nu l}]+e^{-\beta\nu}\D[L_{\nu l}^\dagger]\bigr)
 +\sum_l\D[F_l],\quad
 \D[L](X)=LXL^\dagger-\tfrac12\{L^\dagger L,X\}.
\end{equation}
Here $[H_S,L_{\nu l}]=-\nu L_{\nu l}$, $\gamma_{\nu l}>0$, and $F_l=F_l^\dagger$ commutes with $H_S$. For clarity, the modular normal form diagonalizes the positive coefficient matrix \emph{within each whole Bohr space}. Adjoint modes pair the opposite spaces, with lowering-to-raising Gibbs rate ratio $1:e^{-\beta\nu}$. At frequency zero the partner rates coincide. Any paired operators $B,B^\dagger$ there can be replaced by $(B+B^\dagger)/\sqrt2$ and $(B-B^\dagger)/(i\sqrt2)$, since the sums of their two dissipators agree. Real coefficients can be absorbed in the Hermitian modes. Thus degeneracies and repeated gaps require no assignment of independent rates to individual matrix units.

For each positive-frequency mode take a bath qubit with energies $0,\nu$, probabilities $b_0,b_1$ and $b_1/b_0=e^{-\beta\nu}$. Use the Hermitian interaction
\[
 V_{\nu l}=\sqrt{\gamma_{\nu l}/b_0}
 \bigl(L_{\nu l}\otimes\ket1\bra0+L_{\nu l}^\dagger\otimes\ket0\bra1\bigr).
\]
It conserves total energy and has zero bath mean. For each $F_l$ use a degenerate qubit with bath state $I/2$ and coupling $F_l\otimes\diag(1,-1)$. Form the product bath, with Hamiltonian the sum of the individual Hamiltonians, and sum these couplings, extending each by identities, to get $V_{\mathrm{int}}$. The unitary
\[
 U_h=\exp\bigl(-i\sqrt h\,V_{\mathrm{int}}-ihH_c\otimes I\bigr)
\]
conserves total energy. Its term of order $\sqrt h$ after the bath trace vanishes. The order-$h$ term from $V_{\mathrm{int}}$ is the reduction of $\D[V_{\mathrm{int}}](X\otimes b)$. Cross terms from distinct bath factors vanish because each centered bath factor has zero mean in the product state. For a single qubit the first bath input contributes $b_0(\gamma_{\nu l}/b_0)\D[L_{\nu l}]$, and the second contributes $b_1(\gamma_{\nu l}/b_0)\D[L_{\nu l}^\dagger]$. Each degenerate qubit contributes $\D[F_l]$ since its Pauli square is $I$. The order-$h$ coherent term is $-i[H_c,X]$. The finite fixed interaction and ordinary exponential remainder give $\Phi_h=\id+h\Lind+O(h^{3/2})$. This construction establishes attainability of the derivative, not a common finite-bath dilation at all times.
\end{proof}

\begin{proposition}[Finite-angle mass]\label{prop:tail}
Let $X_h=|A_h|\le2I$ after the polar choice. If $M_{2,h}=O(h)$ then $M_{4,h}=o(h)$ is equivalent to
\begin{equation}\label{eq:lind}
 h^{-1}\Tr\bigl(\tau_h X_h^2\one_{\{X_h>\eta\}}\bigr)\longrightarrow0
 \qquad\text{for every fixed }\eta>0 .
\end{equation}
Either condition forces $\kappa(\Phi_h)/h\to0$. Conversely, if $\delta_h\le rh$ and $\kappa(\Phi_h)\ge kh$ with fixed $r,k>0$, put $D=g_*^2 k^2/(8r)$ and $\eta^2=D/(4r)$. For $m_h=\Tr(\tau_h\one_{\{X_h>\eta\}})$,
\[
 (D/32)\,h\le m_h\le (8r^2/D)\,h .
\]
\end{proposition}
\begin{proof}
On the tail, $X_h^2\le \eta^{-2} X_h^4$. In the opposite direction split the fourth moment at $\eta$, bounding it by $\eta^2 M_{2,h}+4\Tr(\tau_h X_h^2\one_{\{X_h>\eta\}})$. Divide by $h$, take the upper limit and then let $\eta\downarrow0$. Equation \eqref{eq:st} gives the first conclusion. Under the lower defect assumption, \eqref{eq:st} and $M_{2,h}\le2rh$ imply $M_{4,h}\ge Dh$. The sharper split $M_{4,h}\le\eta^2M_{2,h}+16m_h\le Dh/2+16m_h$ gives the lower mass bound. The upper bound follows from $\eta^2m_h\le M_{2,h}$.
\end{proof}
The mass is measured on the \emph{joint} gauged unitary spectrum. For a joint eigenphase $\varphi$, the corresponding $X_h$ eigenvalue is $2|\sin(\varphi/2)|$. The tail projection need not be an identifiable subspace of the bath or define a channel by itself. Failure of \eqref{eq:lind} does not imply nonreciprocity: rare kicks can occur symmetrically in inverse pairs.

\section{Sharp exponents from a population cycle}\label{sec:cycle}
Consider system and active bath qutrits with identical Hamiltonian $\Delta\diag(0,1,2)$, $\Delta>0$. Put $q=e^{-\beta\Delta}$, $Z_b=1+q+q^2$, $g_i=q^i/Z_b$, and $c=q^2/Z_b^2$. In the shell of energy $2\Delta$ the three vectors $\ket{0,2},\ket{1,1},\ket{2,0}$ have common joint weight $c$. Cycle them with a permutation $R$, acting by identity elsewhere, and take
\[
 R_\theta=\exp\{\theta(R-R^\dagger)\},\qquad x=\sqrt3\,\theta,\qquad d=\tfrac23(1-\cos x).
\]
These joint unitaries conserve total energy exactly. The active collision's bath mean at first order in $\theta$ vanishes, since every nonzero off-diagonal entry of $R-R^\dagger$ changes the bath index.

\begin{lemma}\label{lem:cycle}
For $|\theta|\le 2\pi/(3\sqrt3)$ the active channel $\Psi_\theta$ has
\begin{equation}\label{eq:cycle}
\begin{aligned}
 \delta_\theta&=c(6d-d^2),& M_{2,\theta}&=6cd,&
 M_{4,\theta}&=18cd^2,\\
 J_\theta&=\tfrac{4c}{\sqrt3}|\sin x|(1-\cos x).
\end{aligned}
\end{equation}
For the full cyclic permutation $R$ the four quantities $\delta,M_2,M_4,J$ equal $5c,6c,18c,3c$, respectively.
\end{lemma}
\begin{proof}
On the three-dimensional shell write $\Pi=(I+R+R^2)/3$. The exponential on that shell is $\Pi+\cos x(I-\Pi)+(\sin x/\sqrt3)(R-R^\dagger)$, since the real skew generator squares to $-3(I-\Pi)$. Thus each diagonal is $1-d$ and the two off-diagonal amplitudes in each column are $(1-\cos x)/3\pm \sin x/\sqrt3$. The squared-amplitude difference in magnitude is $4(1-\cos x)|\sin x|/(3\sqrt3)$. Each of the three unordered edges carries this imbalance with weight $c$. This yields $J_\theta$.

Tracing over the system gives diagonal $V_{aa}=1-dg_{2-a}$, nonnegative whenever $|\theta|\le 2\pi/(3\sqrt3)$ because $d\le1$ there. Thus $W=I$ is allowed. Summing $\sum_a g_a[1-(1-dg_{2-a})^2]$ and using $g_ag_{2-a}=c$ gives $\delta_\theta$. Off the shell $A=0$; on it the two nontrivial eigenvalues of $A^\dagger A$ are both $2(1-\cos x)=3d$. This gives both moments. For the permutation the shell diagonal is zero, the three directed flows each have weight $c$, and both nonzero squared distances of its eigenvalues from one equal $3$. Substitution gives the stated constants.
\end{proof}
For instance $\beta\Delta=\log 2$ gives $g=(4,2,1)/7$ and $(\delta,M_2,M_4,J)=(20,24,72,12)/49$ for $R$. The associated population jump generator is $T-I$: from state $i$ its only outgoing rate is $g_{2-i}$. Its characteristic polynomial is $z(z^2+z+2/7)$, so its two nonzero eigenvalues are $-1/2\pm i/\sqrt{28}$. In particular this is circulation at the stationary Gibbs weights, without a change of Gibbs distribution.

To control the resource, add one inactive bath level of energy zero and shift the active qutrit energies to $E_p+(0,\Delta,2\Delta)$. Choosing $\beta E_p=\log[Z_b(1-p)/p]$ gives weights $(1-p,pg_0,pg_1,pg_2)$. The controlled direct sum of the identity and $R_\theta$ is itself one energy-conserving unitary. The reduced channel is $(1-p)\id+p\Psi_\theta$. The absolute flow asymmetry, infidelity and both gauged moments are scaled by $p$ (use the direct-sum polar factor). Set $p=p_0h^\alpha$ and $\theta=k\sqrt{h/p}$, with $0<h\le1$ and $0\le\alpha\le1$. Choose $0<p_0<1/2$ and $k>0$ so that $k/\sqrt{p_0}$ lies in $(0,2\pi/(3\sqrt3)]$. The formula in Lemma~\ref{lem:cycle} then gives $J_{k/\sqrt{p_0}}>0$. Then $E_p>0$ and $\B=\log4+\beta E_p+2\beta\Delta$. For $\alpha<1$, $d=\theta^2+O(\theta^4)$, and \eqref{eq:cycle} gives
\begin{equation}\label{eq:sharp}
 \delta_h/h\longrightarrow 6ck^2,\qquad
 J_h/h\sim(6ck^3/\sqrt{p_0})h^{(1-\alpha)/2},\qquad
 \B_h=\alpha\log(1/h)+O(1).
\end{equation}
The vanishing bath mean and finite-dimensional analyticity give $\Psi_\theta=\id+\theta^2 S+O(|\theta|^3)$ for a fixed map $S$. Thus for $\alpha<1$ the reduced difference quotient is $k^2S+O(k^2|\theta|)$ and has a finite limit. The clock matters: with only the active qutrit and $\theta=h^{1/3}$, the same formulas give $J_\theta\sim6ch$ at fixed budget, but $\delta_\theta\sim6ch^{2/3}$, outside Corollary~\ref{cor:budget}. At $\alpha=1$, the derivative is exactly $p_0(\Psi_{k/\sqrt{p_0}}-\id)$, with $J_h/h>0$ constant for angles avoiding the zeros of \eqref{eq:cycle}. From $2J\le\kappa$ and Corollary~\ref{cor:budget}, the quantum defect attains the same orders. We claim exponent sharpness, not equality of the universal numerical constants. Figure~\ref{fig:cycle} shows this interpolation for one set of parameters.
\plate[!htb]{02-population-cycle}{1}{\textbf{A.} Schematic of the full cyclic permutation $R$ on the active shell; the first index is the system label. \textbf{B.} For the partial rotation $R_\theta$, curves labeled by $\alpha$ show $J_h/h$ from \eqref{eq:cycle}, with $\beta\Delta=\log 2$, $p=0.1h^\alpha$ and $\theta=0.08\sqrt{h/p}$. Only the $\alpha=1$ curve stays nonzero as $h\downarrow0$.}{fig:cycle}

There is a second implementation. Give $n$ inactive bath levels energy zero, leaving the active spectrum unshifted. Now $p=Z_b/(n+Z_b)$ and $\width(H_B)=2\Delta$. Taking $n\asymp h^{-\alpha}$ and the same $\theta=k\sqrt{h/p}$ gives the same orders (choose $n$ with $p/h$ convergent and a nonzero limiting imbalance at $\alpha=1$). Thus bounded spectral width permits a persistent defect at dimension of order $1/h$, and bounded dimension permits it at width $\beta^{-1}\log(1/h)+O(1)$; neither order can be smaller. Combining $n\asymp h^{-u}$ with $\beta E_p=v\log(1/h)+O(1)$, $u,v\ge0$, makes $p$ of order $h^{u+v}$, since the active partition function is $Z_be^{-\beta E_p}$. In the four-level construction alone the mean bath energy equals $p(E_p+\sum_i g_i i\Delta)=O(p\log(1/p))$ as $p\to0$. Its entropy is the binary entropy of $p$ plus $pS(g)$, also tending to zero. Neither scalar per incoming ancilla controls the required tail. No bound on resource flux per unit time follows.

\section{Optimal leading cost for an exact dephasing semigroup}\label{sec:phase}
Fix any nondegenerate diagonal $H_S$ on a qutrit. For instance $\Delta\diag(0,1,\sqrt2)$ has unequal gaps. Write $\omega=e^{2\pi i/3}$, $Z=\diag(1,\omega,\omega^2)$, and $\Ad_U(X)=UXU^\dagger$. Let $\lambda>0$, $s=\lambda t$ and
\begin{equation}\label{eq:phase}
 \Lind=\lambda(\Ad_Z-\id),\qquad
 \Phi_t=e^{t\Lind}=\sum_{k=0}^2p_k(s)\Ad_{Z^k},\qquad
 p_k(s)=e^{-s}\sum_{n\equiv k\ ({\rm mod}\ 3)}\frac{s^n}{n!}.
\end{equation}
The sum is over nonnegative integers. Every diagonal state is fixed, so the semigroup is not primitive. Expanding $e^{s\Ad_Z}$ proves \eqref{eq:phase} and shows that each $p_k(s)$ is strictly positive for $s>0$. Equivalently, the three-point roots-of-unity filter on the exponential series gives
\[
 p_k(s)=\tfrac13\bigl[1+2e^{-3s/2}\cos(\sqrt3\,s/2-2\pi k/3)\bigr].
\] Define $\B_{\min}(\Phi)$ as the infimum of \eqref{eq:budget} over all implementations \eqref{eq:collision} of the \emph{exact channel}, at the fixed $H_S,\beta$.

\begin{theorem}[Exact-channel cost]\label{thm:exact}
For the semigroup \eqref{eq:phase}, $\kappa(\Phi_t)=2|p_1(s)-p_2(s)|$ and $\kappa(\Lind)=2\lambda$. As $s\downarrow0$,
\begin{equation}\label{eq:best}
 \B_{\min}(\Phi_t)=\log(1/s)+O(1).
\end{equation}
A four-level Gibbs bath gives an exact upper bound $\log(1/s)+\log12+o(1)$. The lower bound holds without any restriction on bath dimension or on the form of its interaction. The leading-coefficient lower bound also holds for thermal operations approximating $\Phi_t$ to $o(t)$ in diamond norm.
\end{theorem}

\subsection{The defect and the lower bound}
The reverse of each $\Ad_{Z^k}$ is $\Ad_{Z^{-k}}$, since $Z$ commutes with $g$. Thus the forward-minus-reverse map is
\[
 T=(p_1-p_2)(\Ad_Z-\Ad_{Z^2}).
\]
The cyclic shift $P\ket j=\ket{j+1\bmod 3}$ conjugates $Z$ to $\omega^{-1}Z$, so $T$ is invariant under conjugation by $\Ad_P$. The admissible Hamiltonians in \eqref{eq:kappa} are all diagonal. Conjugating such a $q$ by the three powers of $P$ and averaging gives $(\Tr q/3)I$. Convexity of the norm and unitary invariance therefore give $\norm T_\diamond\le \norm{T-i[q,\cdot]}_\diamond$ for every trial $q$. This twirl is a proof of a norm inequality, not a step requiring $P$ to conserve energy. The channels $\Ad_Z$ and $\Ad_{Z^2}$ send $\ket{+}=3^{-1/2}\sum_j\ket j$ to orthogonal states, because $\bra{+}Z\ket{+}=0$. Hence their diamond distance is exactly two. The same calculation with $\lambda$ in place of $p_1-p_2$ gives the generator defect. On the matrix units $\ket i\bra j$ its eigenvalues are $\lambda(\omega^{i-j}-1)$; the three oriented edges $01,12,20$ have total imaginary part $-3\sqrt3\,\lambda/2$, another way to see why a diagonal commutator cannot suffice \cite{fagnola}.

Let $d_g=1-|\Tr(gZ)|^2$. It is positive by faithfulness, since the three unit phases differ. In \eqref{eq:phase}, $\Ad_{Z^{\pm1}}$ both have entanglement infidelity $d_g$. In particular
\[
 \delta(\Phi_t)=d_g(p_1+p_2)=d_g s+O(s^2),\quad
 p_1=s+O(s^2),\quad p_2=s^2/2+O(s^3).
\]
Rearranging \eqref{eq:K} now yields, for every exact implementation at small $s$,
\begin{equation}\label{eq:qutlow}
 \B\ge\log\!\frac{g_*^3\kappa(\Phi_t)^2}{32\delta(\Phi_t)^3}
 =\log(1/s)+\log\!\frac{g_*^3}{8d_g^3}+o(1).
\end{equation}
Entanglement fidelity changes by at most the diamond distance, by testing a purification. Taking the reverse is bounded on this fixed finite-dimensional space and the quotient norm is Lipschitz. Thus a thermal channel within $o(t)$ has the same two leading terms $\kappa=2s+o(s)$ and $\delta=d_g s+o(s)$, implying the same lower asymptotic bound.

\subsection{Encoding the two-kick weight in the active phases}
The elementary three-level implementation of \eqref{eq:phase} chooses bath energies $-\beta^{-1}\log p_k$ and applies $Z^k$ conditioned on label $k$. It conserves energy and works for \emph{every} $t>0$. But its smallest weight is $\sim s^2/2$, so its budget is
\[
 \log3+\log(\max p_k/\min p_k)=2\log(1/s)+\log6+o(1).
\]
To reach \eqref{eq:qutlow} at leading order without an external coin, use three shifted phase profiles instead of the three count labels. For $s$ near zero define
\[
 r=p_2/p_1,\quad b_r=\sqrt r,\quad
 u=\frac{\sqrt3\,b_r}{2+b_r},\quad \varepsilon=2\arctan u,\qquad
 D=\diag(1,\omega e^{i\varepsilon},\omega^2 e^{-i\varepsilon}).
\]
Although $P$ need not conserve energy, each $D_j=P^jDP^{-j}$ is diagonal. Expand $D=\sum_k f_k Z^k$ by the three-point discrete Fourier transform of its diagonal. Under conjugation by $P^j$ a term $Z^k$ picks up $\omega^{-jk}$. Averaging $\Ad_{D_j}$ over $j$ kills all the cross terms $Z^k X(Z^l)^\dagger$ with $k\ne l$, giving
\[
 \tfrac13\sum_j\Ad_{D_j}=\sum_k q_k\Ad_{Z^k},\qquad q_k=|f_k|^2,\qquad\sum_kq_k=1.
\]
The coefficients here are real:
\begin{align*}
 3f_1&=1+2\cos\varepsilon,\\
 3f_2&=1-\cos\varepsilon+\sqrt3\sin\varepsilon,\qquad
 3f_0=1-\cos\varepsilon-\sqrt3\sin\varepsilon.
\end{align*}
Since $0<u<\sqrt3$, $3f_1=(3-u^2)/(1+u^2)>0$. The half-angle ratios are
\[
 f_2/f_1=2u/(\sqrt3-u)=b_r,\qquad
 f_0/f_1=-2u/(\sqrt3+u)=-b_r/(1+b_r).
\]
Therefore $q_2/q_1=r$ and $q_0/q_1=r/(1+b_r)^2$. Define the active weight
\begin{equation}\label{eq:w}
 w=p_1/q_1=p_1+p_2+\frac{p_2}{(1+\sqrt{p_2/p_1})^2}.
\end{equation}
It satisfies $wq_1=p_1,\ wq_2=p_2$. Normalization fixes the identity coefficient. For $0<s\le 1/10$, use a Poisson random variable $N$ of mean $s$: $p_1+p_2\le\Pr(N\ge1)\le s$, while $p_2\le\Pr(N\ge2)\le\mathbb E[N(N-1)]/2=s^2/2$. Hence $0<w\le s+s^2/2<3/4$, and
\begin{equation}\label{eq:exact4}
 \Phi_t=(1-w)\id+\frac{w}{3}\sum_{j=0}^2\Ad_{D_j}
\end{equation}
is an exact convex decomposition, not a truncation of the Poisson process.

Take $H_B=\diag(0,E,E,E)$ with $\beta E=\log[3(1-w)/w]>0$. Its Gibbs weights are $1-w,w/3,w/3,w/3$. On the ground label act by $I$ and on the three excited labels by $D_0,D_1,D_2$. These four diagonal controlled operations define one joint unitary conserving total energy, so \eqref{eq:exact4} is an exact realization. Equation \eqref{eq:w} gives $w/s\to1$, and the half-angle formula gives $\varepsilon\sim\sqrt{3s/2}$. Thus
\[
 \B=\log4+\log[3(1-w)/w]=\log(1/s)+\log12+o(1).
\]
Combined with \eqref{eq:qutlow}, this proves Theorem~\ref{thm:exact}. All three rare bath weights are now of order $s$; the relative $O(s)$ two-kick fraction within the active sector is encoded in a Fourier \emph{amplitude} of order $\sqrt s$. We do not assert that four levels are necessary or that $\log 12$ is the optimal additive constant. Optimizing the thermal weights is different from minimizing mixed-unitary rank \cite{girard}. The two implementations and their Gibbs weights are compared in Figure~\ref{fig:phase}.
\plate{03-exact-dephasing}{1}{Two exact dilations of the \emph{same} channel. \textbf{A.} The least Gibbs weight is $p_2\sim s^2/2$ for the three count labels, versus $w/3\sim s/3$ for the four-level shifted-phase construction. \textbf{B.} The same markers distinguish the two constructions in both panels. Their budgets have limiting slopes two and one against $\log(1/s)$. Each symbol is one of 37 evaluated steps, $10^{-10}\le s=\lambda t\le0.1$; lines connect evaluations, not fits. Neither curve is an optimization over dilations.}{fig:phase}

\section{Operational generators and the order of the limits}
An exact thermal operation at each positive time is a different condition from a common bound on resources as the time interval shrinks. Indeed \eqref{eq:phase} gives an exact operation on \emph{every subinterval} by time homogeneity. Nevertheless the generator has positive $\kappa$ and cannot be obtained as a bounded-budget tangent under Theorem~\ref{thm:tangent}. The distinction persists if the set of exact operations is closed before one tests membership of this semigroup.

Here are two specific connections. In Theorem~2 of vom Ende, Malvetti, Dirr and Schulte-Herbr\"uggen \cite{vom}, a Hermitian energy-conserving interaction supplies jump operators obtained by weighting its bath blocks with the square roots of the incoming Gibbs probabilities. A block from label $a$ to $z$ and the reverse block are adjoints before weighting. Their rates are proportional to $b_a,b_z$ with the appropriate Boltzmann ratio. Equal-energy labels give equal adjoint rates, and diagonal blocks are Hermitian. These generators are therefore of form \eqref{eq:cone}. That property is closed: the symmetry, covariance and quotient conditions are closed, and limits of GKSL generators still generate channels. Consider Conjecture~1 of \cite{vom} under its unrestricted operational Lie-wedge reading: the Theorem~2 family should be complete up to closure. The curve \eqref{eq:phase} lies in the exact thermal operations for every $t\ge0$, hence its generator lies in that wedge. But $\kappa(\Lind)>0$ excludes it from the proposed closure. This does not affect their constructive theorem.

Proposition~4 in the cited v1 of Luo et al.\ \cite{luo} identifies operational Markovian thermal-operation generators with those of a regular energy-conserving thermal collision model. Under the operational reading of their Eq.~(67), all interval propagators of \eqref{eq:phase} are exact thermal operations. In their Appendix~E (before Eq.~(E14)) the bath Hamiltonian is taken independent of the discretization; the argument following Eq.~(E21) considers stronger interactions. A pointwise thermal representation does not supply a single finite bath with a fixed Hamiltonian. Bounded spectral width alone is not sufficient if dimension may grow, as the population example in Section~\ref{sec:cycle} shows. In fact \eqref{eq:qutlow} rules out \emph{every} uniformly bounded-budget representation of these short-time maps. Thus the implication from the unrestricted operational generator to the stated regular class fails under that reading. The regular weak-collision construction itself is unaffected. This is a generator and path statement, not a claim that no single endpoint admits another path.

The constants in \eqref{eq:J}--\eqref{eq:K} deteriorate when $g_*$ is small. We have neither a uniform thermodynamic limit nor a zero-temperature theorem. The threshold does not classify every unbounded-budget tangent. The joint tail estimate provides no decomposition into independent jump channels. Finally, fresh ancillas and step-dependent controlled phases do not describe a finite closed bath that implements an irreversible semigroup for arbitrarily long times.

\section{Numerical controls}
The diamond-norm result is analytic; no independent semidefinite-program calculation is reported. The checks below come from two separate programs. They do not reproduce an earlier 120-sample run, for which neither the original program nor the raw output is available. We report finite checks to make signs, factors and degeneracy conventions testable. In 240 seeded block-unitary simulations, five pairs of system and bath spectra included simple, repeated and fully degenerate energies. A further energy-block unitary on the bath introduced large invisible motion. The largest Frobenius discrepancies in gauge invariance, reverse dilation and \eqref{eq:res} were $3.41\times 10^{-15}$, $3.28\times 10^{-15}$ and $3.42\times 10^{-15}$ or smaller. All eight largest signed inequality residuals were nonpositive (test tolerance $10^{-10}$). These include the purified Gibbs-state test in \eqref{eq:constrained}, not a supremum over inputs. A separate set of 100 qutrit collisions tested the reverse and \eqref{eq:res} on matrix units, with respective maxima below $7.9\times 10^{-16}$ and $4.5\times 10^{-16}$.

For the population cycle at $\beta\Delta=\log2$, direct matrices at five angles gave a largest absolute discrepancy below $3.01\times 10^{-16}$ from \eqref{eq:cycle}. With $p_0=0.1$, $k=0.08$, a log--log fit to $J_h/h$ on 61 logarithmically spaced points from $10^{-12}$ to $10^{-6}$ gave
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Budget fraction $\alpha$ & 0 & 0.25 & 0.5 & 0.75 & 1\\
\midrule
Predicted exponent & 0.5 & 0.375 & 0.25 & 0.125 & 0\\
Fitted exponent & 0.500000 & 0.375000 & 0.249998 & 0.124909 & 0.000000\\
\bottomrule
\end{tabular}
\end{center}
For the coherence example, 37 logarithmically spaced values $10^{-10}\le s\le0.1$ gave a maximum entrywise channel mismatch below $2.23\times 10^{-16}$ in \eqref{eq:exact4}. The small-$s$ budget slopes on the first 15 points were $1.000000026$ and $2.000000000$ for the four-level and count-label implementations. A converse check for energies $(0,0,1,1)$ with a complex lowering mode and Hermitian zero-frequency noise gave detailed-balance residual below $5.4\times 10^{-16}$ and exact conservation to reported precision. The Frobenius error of the reduced difference quotient fell from $4.11\times 10^{-3}$ or less at $h=10^{-3}$ to $4.11\times 10^{-6}$ or less at $h=10^{-6}$. These are finite controls on the constructions, not bounds for other bath families.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis and critique. Astra 6.2 Ultra assisted with manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}